\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[inner=26mm,outer=26mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,xcolor,fancyhdr,microtype,hyperref,enumitem}
\definecolor{ink}{HTML}{172C3C}
\definecolor{accent}{HTML}{04645D}
\definecolor{dim}{HTML}{4B6070}
\hypersetup{colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[thm]{Remark}
\setlist{itemsep=3pt,topsep=5pt,parsep=0pt}
\definecolor{titleink}{HTML}{123A50}
\definecolor{contact}{HTML}{006957}
\newcommand{\topmatter}[2]{%
\thispagestyle{fancy}
\begingroup
\setlength{\parskip}{0pt}
\raggedright
{\rmfamily\bfseries\fontsize{23}{29}\selectfont\color{titleink}#1\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\large\color{titleink}Juan Rusakiewicz Serna}%
\hfill{\sffamily\small\hypersetup{urlcolor=contact}%
\href{https://orcid.org/0009-0005-3830-8689}{ORCID\enspace 0009-0005-3830-8689}}\par
\vspace{2pt}
{\itshape Independent Researcher, Spain\par
\hypersetup{urlcolor=contact}\href{mailto:juan@rusakiewicz.com}{juan@rusakiewicz.com}\par}
\endgroup
\vspace{7pt}
\noindent\textbf{Abstract.} #2\par\medskip}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\ZFC}{\mathsf{ZFC}}

\providecommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\problemid}{1176}
\newcommand{\runningtitle}{Simultaneous chromatic number}
\newcommand{\PP}{\mathbb P}
\newcommand{\Con}{\operatorname{Con}}

\newcommand{\res}{\mathbin{\upharpoonright}}

\newcommand{\col}{\mathcal C}
\newcommand{\cof}{\operatorname{cf}}
\newcommand{\force}{\Vdash}

\hypersetup{pdftitle={A set forcing for the failure of simultaneous chromatic number at aleph one},pdfauthor={Juan Rusakiewicz Serna},
  pdfsubject={Independent Researcher, Spain. Correspondence: juan@rusakiewicz.com. ORCID: 0009-0005-3830-8689},
  pdfkeywords={Erdos problem 1176, simultaneous chromatic number, forcing, relative independence, Lean, III-C3c}}
\begin{document}
\topmatter{A set forcing for the failure of\\ simultaneous chromatic number at \(\aleph_1\)}{%
We give a countably closed set forcing that adds a graph on \(\omega_1\) of chromatic
number \(\aleph_1\) for which every binary edge colouring admits a countable partition of
the vertices into homogeneous sets. A reflection property at one ladder is preserved
through the construction. A bound on the number of linked sets gives
bookkeeping in ZFC, with no cardinal arithmetic assumption. This removes the Woodin
cardinal hypothesis in the negative consistency implication announced by Howe,
Huffman, Kohlmeyer and Kruer. Together with a theorem of Hajnal and Komj\'ath it gives
relative independence for Erd\H os problem 1176. Both answers remain possible under GCH, relative to the consistency of
ZFC. The Lean supplement proves both relative consistency
implications with GCH by interpreting constructibility and forcing.
For the positive direction it formalizes the Cohen argument of
Hajnal and Komj\'ath.}

\section{The question and the result}
Write \(Q\) for the assertion that every graph \(G=(V,E)\) of chromatic number
\(\aleph_1\) admits a map \(c:E\to\omega_1\) satisfying
\[
  \forall f:V\to\omega\quad \exists n<\omega\quad\forall\xi<\omega_1\quad
  \exists\{x,y\}\in E\quad f(x)=f(y)=n,\quad c(\{x,y\})=\xi .
\]
Here \(V\) is arbitrary. In particular the single class \(n\) must work for all
\(\xi\). The problem is attributed to Erd\H os, Galvin and Hajnal \cite{FC}.

\begin{thm}\label{main}
In ZFC there is a countably closed forcing \(\PP\) of size at most
\(2^{2^{2^{\aleph_1}}}\) forcing the existence of a graph on \(\omega_1\) of
chromatic number \(\aleph_1\) such that every map \(E\to 2\) has a countable
partition of the vertex set into classes on each of which the induced edges are
monochromatic. Edgeless classes are allowed.
\end{thm}
\begin{cor}\label{ind}
\(\Con(\ZFC)\) implies both \(\Con(\ZFC+Q)\) and \(\Con(\ZFC+\neg Q)\).
\end{cor}
\begin{proof}
For the negative direction, mark just the edges of colour \(0\) in any putative
witness \(c\). Each class from Theorem~\ref{main} misses either \(0\) or \(1\).
Apply the set forcing theorem as detailed in Appendix~\ref{transfer}. For the positive direction use Theorem~1 of
Hajnal and Komj\'ath \cite{HK} with \(\kappa=\aleph_0\).
Its hypothesis \(\kappa^{<\kappa}=\kappa\) is automatic, and its conclusion
applies to arbitrary vertex sets.
\end{proof}
Howe, Huffman, Kohlmeyer and Kruer \cite{HHKK} previously announced the negative
implication from the consistency of a Woodin cardinal, with the same binary
homogeneity property. Our argument uses a different forcing and does not use
that implication. A related use of countable closure under witness functions
and ladder data occurs in the same authors' work on Taylor's
conjecture \cite[Sections 5--6]{Taylor}. That result concerns finite
subgraphs. Here reflection must survive adding columns for all names.
For context, Xiang \cite{Xiang} uses a first-order formalization of
constructibility and forcing for three other Erd\H os problems. We make
no priority claim for the formalization method.

The distinction between a consistency result and a ZFC
counterexample matters here. In the Cohen extension of \cite{HK}, \(Q\) holds.

\paragraph{Guide to verification.}
The successor argument in Section~\ref{succ} protects the chromatic
number against new countable colourings. Section~\ref{book} assigns a
single coordinate to a name for an entire set of edges. For the
relative consistency argument, read Appendix~\ref{transfer} together
with the scope discussion in Section~\ref{positive}. Appendix~\ref{smaller}
reduces the size bound and treats GCH. Appendix~\ref{antichains}
changes only the bookkeeping.

\section{Conditions and restrictions}\label{cond}
All the construction through Section~\ref{conclude} is in ZFC.
Put \(W=\omega_1\), \(\lambda=2^{2^{\aleph_1}}\) and let \(K\) be the initial
ordinal of cardinality \(2^\lambda\). Write \(\col=2\times\omega\).
A precondition \(p\) consists of the following countable data.
\begin{enumerate}[label=(\roman*)]
\item A height \(h_p\in W\) and sets \(L^p_v\subseteq v\) for \(v\le h_p\)
such that \(L^p_v\cap(e+1)\) is finite for every \(e<v\).
\item A support \(S_p\subseteq K\) of size at most \(\aleph_0\) and, for
each \(a\in S_p\), a column \(f^p_a:h_p+1\to\col\).
\end{enumerate}
Let \(q\le p\) mean \(h_q\ge h_p\), agreement of the ladders through \(h_p\),
\(S_q\supseteq S_p\), and agreement of all old columns through \(h_p\).
For \(b\le K\) write \(p\res b\) for the precondition with support \(S_p\cap b\)
and the same height, ladders and retained columns. Use empty ladders and default
values outside the displayed domains when convenient.

Fix any family of predicates \(N_a(r,u,v)\) for \(a<K\), preconditions \(r\)
and \(u,v\in W\). Section~\ref{book} will specify one choice. Given a poset of
conditions \(P\), a predicate \(R\) on it and \(x\in P\), write
\[
\begin{aligned}
 x\force_P[R=0]&\iff\text{no }y\in P,\ y\le x,\text{ satisfies }R,\\
 x\force_P[R=1]&\iff\text{for every }y\le x\text{ in }P
                 \text{ some }z\le y\text{ in }P\text{ satisfies }R .
\end{aligned}
\]
These are order-theoretic tests. For arbitrary \(R\) we use only
the two displayed definitions. For a downward closed \(R\) the
positive test is density of \(R\) below \(x\).
Both tests persist under strengthening. They are incompatible, and a condition
can always be strengthened to pass one of them.

Define \(\PP_b\) for \(b\le K\) by recursion. Its elements have support
contained in \(b\). At every \(a\in S_p\), require \(p\res a\in\PP_a\)
and the following legality test for all \(v\le h_p\), \(u\in L^p_v\).
\begin{equation}\label{legal}
  f^p_a(u)=f^p_a(v)=(i,m)
  \quad\Longrightarrow\quad
  p\res a\force_{\PP_a}[N_a(\,\cdot\,,u,v)=i].
\end{equation}
Set \(\PP=\PP_K\). Restriction to \(b\le c\) takes \(\PP_c\) to \(\PP_b\),
preserves the ordering, and \(\PP_b\subseteq\PP_c\).
These facts follow directly from the equality of iterated restrictions.
In particular any legal condition whose support is contained in
\(b\) belongs to \(\PP_b\), regardless of the level at which we found it.
The weakest condition has height zero and empty support.

\begin{lem}[Filling columns]\label{fill}
If \(p\in\PP_c\), \(b\le c\), and \(q\in\PP_b\) extends \(p\res b\), there
is \(t\in\PP_c\) extending \(p\) with \(t\res b=q\), \(h_t=h_q\).
For each \(a\in S_p\setminus b\) we may prescribe one colour \(z_a\in\col\)
to be avoided by that column on \((h_p,h_q]\).
\end{lem}
\begin{proof}
Keep \(q\) and restore the old columns at and above \(b\) through \(h_p\).
On the remaining interval, give column \(a\) first bit opposite to that of
\(z_a\). Choose its second entries injectively on the interval. At \(v\)
exclude also the second entries at the finitely many old points
of \(L^q_v\cap(h_p+1)\). This can be done in an enumeration by natural
numbers, since only finitely many previous choices have to be avoided.
No new edge with equal entries has been created in a restored column.
The old tests persist since the restrictions extend the old ones.
Formally, verify legality by induction in the support order.
The same construction fills any newly prescribed columns above a cutoff
\(e\le h_q\) provided their tests through \(e\) hold.
\end{proof}

Heights can be raised past any prescribed countable ordinal by adding empty
ladders and filling the columns. For \(a<b\) a missing coordinate \(a\) can be
added to \(p\in\PP_b\). First add it over \(p\res a\) in \(\PP_{a+1}\) with
arbitrary value at zero, using the filling rule thereafter. Then apply
Lemma~\ref{fill} to restore the tail above \(a\).

\begin{lem}[Fusion]\label{fusion}
Suppose \(b_n\le b\) are nondecreasing and \(q_n\in\PP_{b_n}\) satisfy
\(q_{n+1}\res b_n\le q_n\) with strictly increasing heights.
There is \(q_*\in\PP_b\) with \(q_*\res b_n\le q_n\) for every \(n\).
Every \(\PP_b\) is countably closed.
\end{lem}
\begin{proof}
Take the union of the supports, ladders and columns, and at
\(d_*=\sup_n h_{q_n}\) put an empty ladder and arbitrary column entries.
Every test below \(d_*\) occurs at some finite step. The new restrictions
extend the relevant old restrictions, so the tests hold by induction on the
coordinate. There is no test at the new height. If heights in a decreasing
sequence eventually stabilize, take the direct union at their final height.
This also proves the closure assertion. In particular countably many dense
downward closed requirements below a condition can be met simultaneously.
\end{proof}

\section{Reflection at one ladder}\label{reflect}
We prove the part of the argument that keeps the chromatic number
uncountable. This part is uniform in the predicates \(N_a\).

Take a large regular \(\Theta\) and a countable elementary substructure
\(M\prec H_\Theta\) containing all the fixed parameters, including the
system of posets and the predicates. Extra parameters such as a starting
condition will be specified when needed. Take \(\Theta\) regular above the hereditary sizes
of the data and their required power sets, large enough for
the sets of relations below. Write \(d=M\cap\omega_1\), a countable limit
ordinal. Every countable set belonging to \(M\) is contained in \(M\).
In particular, for \(p\in M\) its support is contained in \(M\) and
\(h_p<d\). Every finite set of ordinals below \(d\) belongs to \(M\).

For \(b\in M\cap(K+1)\) call \(q\in\PP_b\) \emph{good at \(b\)} if \(h_q\ge d\)
and for every relation \(A\subseteq\mathrm{Pre}\times W\) belonging to \(M\),
\begin{equation}\label{good}
\begin{split}
 (\exists r\in\PP_b)\ (r\le q\ \land\ A(r,d))\quad\Longrightarrow\quad
 &(\exists u\in L^q_d)(\exists s\in M\cap\PP_b)\\[-2pt]
 &\hspace{8mm}(q\le s\ \land\ A(s,u)).
\end{split}
\end{equation}
The relation \(A\) need not be hereditary. The direction \(q\le s\) on
the right is important.

\begin{lem}\label{generic}
Goodness is preserved by strengthening at the same level. If \(q\) is
good, \(D\in M\) is a set of conditions and some extension of \(q\) in \(\PP_b\) is
in \(D\), then \(q\le s\) for some \(s\in M\cap D\cap\PP_b\).
Consequently if \(q\) is compatible with \(x\in M\cap\PP_b\), then
\(q\le x\).
\end{lem}
\begin{proof}
The ladder at \(d\) is already fixed. Apply \eqref{good} to
\(A(r,v)\iff r\in D\). For the last assertion take
\(D=\{s\in\PP_b:s\le x\}\).
\end{proof}

\begin{lem}[Level zero]\label{zero}
For \(p\in M\cap\PP_0\) some \(q\le p\) is good at zero.
\end{lem}
\begin{proof}
Enumerate the relations in \(M\) as \(A_n\), and fix \(e_n<d\) increasing
cofinally in \(d\). Construct decreasing \(p_n\in M\cap\PP_0\) starting
from \(p\). If some \(r\le p_n\) satisfies \(A_n(r,d)\), then by
elementarity we can find \(s_n\le p_n\) in \(M\) and \(u_n<d\) above
\(e_n\) and all previously chosen points with \(A_n(s_n,u_n)\).
Indeed \(d\) and \(r\) witness the relevant existential formula in
\(H_\Theta\). In this case extend \(s_n\), and otherwise extend \(p_n\),
inside \(M\) to \(p_{n+1}\) of height above \(e_n\) and \(h_{p_n}\).
Take the union and give the new top \(d\) the ladder of the selected
\(u_n\). Its bounded initial segments are finite. There are no column
tests at this level. If an extension realizes \(A_n\) at \(d\), the
selection was made at step \(n\), as required.
\end{proof}

\section{The successor step}\label{succ}
\begin{lem}\label{successor}
Let \(a\in M\cap K\), \(p\in M\cap\PP_{a+1}\) and \(q\) be good at \(a\)
with \(q\le p\res a\). Some \(t\in\PP_{a+1}\) is good at \(a+1\),
extends \(p\), and has \(t\res a\le q\).
\end{lem}
\begin{proof}
We first choose the value at \(d\) of the new column. Then we arrange
all the requirements for reflection without violating the tests at \(d\).
The order of these choices matters. Imagine a ladder indexed in order
by \((0,0),(1,0),(0,1),(1,1),\ldots\), with each point already assigned
its index as label. Let the test at that point and \(d\) constantly
select the opposite bit. Every finite part allows a new label at \(d\),
yet every possible label fails somewhere on the whole ladder. This
illustrates the obstruction to filling the last row after arbitrary
earlier choices. It makes no assertion about goodness of those choices.

\paragraph{Choosing a bit.}
Put \(L=L^q_d\). Strengthen \(q\) to \(q_1\) deciding all the tests
\(N_a(\,\cdot\,,u,d)\) for \(u\in L\), by Lemma~\ref{fusion}. Write
\(c(u)\) for the answers. There are \(q_2\le q_1\) and \(i<2\) such that,
for all relations \(A\in M\) and all \(r\le q_2\) in \(\PP_a\),
\begin{equation}\label{bit}
 A(r,d)\ \Longrightarrow\
 \exists u\in L\ \exists s\in M\cap\PP_a\
  [c(u)=i,\ r\le s,\ A(s,u)] .
\end{equation}
To negate this assertion one must have a failure for \emph{each}
proposed strengthening and bit. Starting with that negation, choose \(r_0\le q_1\) and \(A_0\in M\) witnessing failure
for \(i=0\), then \(r_1\le r_0\) and \(A_1\in M\) witnessing failure
for \(i=1\). The relation
\[
  B(r,v)\iff r\in\PP_a\ \land\
  \bigwedge_{j=0,1}\exists s_j\in\PP_a\
           (r\le s_j\ \land\ A_j(s_j,v))
\]
belongs to \(M\) and holds at \((r_1,d)\). Goodness of \(q_1\) supplies
\(u\in L\) and \(w\in M\cap\PP_a\) with \(q_1\le w\) and \(B(w,u)\).
Take the two witnesses \(s_j\) in \(M\) by elementarity. For
\(j=c(u)\) we have \(r_j\le q_1\le w\le s_j\), a contradiction.

Write \(B_-=\{u\in L:c(u)\ne i\}\). By adding the column over its own
restriction if necessary we may take \(a\in S_p\) without changing \(p\res a\),
working inside \(M\). Choose \(z=(i,m)\) different from all values of
\(f^p_a\) on \(B_-\cap(h_p+1)\), a finite set. Every choice of \(z\)
belongs to \(M\). We will assign \(z\) to \(d\).

\paragraph{Raising heights inside \(M\).}
Suppose \(g\le q_2\) in \(\PP_a\), \(x\in M\cap\PP_{a+1}\), \(a\in S_x\)
and \(g\le x\res a\). For every \(e<d\) we can extend \(x\) in \(M\)
to \(x'\) of height at least \(e\), with \(g\le x'\res a\), using no
\(z\) at new points in column \(a\). Indeed, apply Lemma~\ref{generic}
to the conditions extending \(x\res a\) of height at least \(e\), and then
apply Lemma~\ref{fill} inside \(M\) to the resulting condition.

\paragraph{A finite avoidance test.}
Say that \(t\) avoids \(z\) on \(F\) if \(f^t_a(w)\ne z\) for every
\(w\in F\) with \(w\le h_t\). Given \(x\) as above and \(A\in M\), let
\(H(r,v)\) mean \(r\in\PP_a\) and the following statement.
For every finite \(F\subseteq W\) above \(h_x\) with \(v\notin F\)
and every \(r'\le r\) in \(\PP_a\), there is \(t\in\PP_{a+1}\) such that
\begin{equation}\label{hit}
 t\le x,\qquad t\res a\le r',\qquad
 t\text{ avoids }z\text{ on }F,\qquad A(t,v).
\end{equation}
All parameters of \(H\) are in \(M\), including \(x,z,A,a\).
The external condition \(g\) and ordinal \(d\) are not parameters.
The finite sets in the definition range over all of \(W\).
This relation is in \(M\). The set \(B_-\) itself is not used as a parameter.

We need a closure observation. If \(H(s,u)\) holds, densely below \(s\)
there are \(y\in\PP_a\) such that for every finite
\(F\subseteq(h_x,h_y]\) with \(u\notin F\) there is \(t\le x\) in
\(\PP_{a+1}\) with
\begin{equation}\label{closed}
 y\le t\res a,\qquad t\text{ avoids }z\text{ on }F,\qquad A(t,u).
\end{equation}
To see this, start below \(s\) and form a decreasing sequence \(y_j\)
of strictly increasing heights. At each step meet, simultaneously, the
countably many requirements indexed by the eligible finite subsets
of \((h_x,h_{y_j}]\). For each \(F\) the existence of a witness with
\(y_{j+1}\le t\res a\) is a downward closed dense requirement, by
\eqref{hit} applied to the current condition and then taking \(t\res a\).
Use Lemma~\ref{fusion} to meet them and raise the height. Fuse to height
\(h_y=\sup_j h_{y_j}\). For a finite \(F\) at the limit, use a stage
containing \(F\setminus\{h_y\}\) within its height. The resulting witness
has \(h_t\le h_{y_{j+1}}<h_y\), so omitting the new endpoint causes no
problem for avoidance. This proves \eqref{closed}.

\paragraph{Construction for all relations.}
Enumerate \(A_n\) and \(e_n\) as at level zero. Build decreasing sequences
\(g_n\in\PP_a\) and \(x_n\in M\cap\PP_{a+1}\), starting with \(q_2,p\).
Maintain \(g_n\le x_n\res a\) and avoidance of \(z\) by \(x_n\) on
\(B_-\) within its height. Make the heights of the \(g_n\) strictly
increasing, and impose \(h_{x_{n+1}}\ge e_n\). Fix \(n\), and write
\(x=x_n,\ g=g_n,\ A=A_n\).

\emph{Case 1.} Some \(r\le g\) satisfies \(H(r,d)\). By \eqref{bit}
choose \(u\in L\setminus B_-\) and \(s\in M\cap\PP_a\) with \(r\le s\)
and \(H(s,u)\). Apply the closure observation and Lemma~\ref{generic}
to the good condition \(r\). The set of conditions below \(s\)
having the closure property is in \(M\), since \(u<d\).
In fact density provides an extension of \(r\) in this set.
Reflection gives a \emph{weaker} condition in the same set, which
is why we can use it without changing \(r\).
We obtain \(y\in M\cap\PP_a\) with \(r\le y\le s\) satisfying
\eqref{closed}. Take
\(F=B_-\cap(h_x,h_y]\). This set is finite and belongs to \(M\)
since \(h_y<d\). Also \(u\notin F\). Choose the witness \(t\) of
\eqref{closed} in \(M\). As \(h_t\le h_y\), it avoids \(z\) on all of
\(B_-\) within its height. Raise \(t\) inside \(M\) along \(r\) as above
to obtain \(x_{n+1}\), and raise \(r\) to \(g_{n+1}\). Record the witness
\(t\ge x_{n+1}\) and \(A(t,u)\).

\emph{Case 2.} Otherwise \(H(g,d)\) fails. Choose a finite \(F\) above
\(h_x\) omitting \(d\), and \(r'\le g\) such that no \(t\) satisfies
\eqref{hit} for \(v=d\). Raise \(r'\) to \(g_{n+1}\) above \(h_g\) and all
of \(F\). Raise \(x\) inside \(M\) along \(g_{n+1}\) to \(x_{n+1}\) past
\(F\cap d\) and at least to \(e_n\), avoiding \(z\) throughout the new
interval. The part of \(F\) above \(d\) will be handled in the last filling.

\paragraph{Finishing the successor.}
Fuse the \(g_n\) to \(g_*\). Over this condition put column \(a\)
equal to the union of the \(x_n\) columns below \(d\), with value \(z\)
at \(d\). Every test below \(d\) already held in some \(x_n\).
If \(u\in L\) has value \(z\), then \(u\notin B_-\), so the test at
\((u,d)\) holds by the choice of \(q_1\) and \(i\). Fill above \(d\)
avoiding \(z\) by Lemma~\ref{fill}. The result \(t_*\) extends every
\(x_n\), and \(t_*\res a=g_*\).
For \(A_n\), Case 1 gave a witness as in \eqref{good}. In Case 2 any
extension of \(t_*\) avoids \(z\) on the recorded \(F\), below \(d\)
by \(x_{n+1}\), above \(d\) by the final filling. Its restriction to
\(a\) extends \(r'\), so it cannot satisfy \(A_n\) at \(d\).
This gives goodness of \(t_*\) at \(a+1\).
\end{proof}

\section{Limits and chromatic number}\label{limits}
\begin{lem}\label{extend}
Let \(a\le b\) be in \(M\cap(K+1)\), \(p\in M\cap\PP_b\) and \(q\)
be good at \(a\) with \(q\le p\res a\). Some \(t\in\PP_b\) is good at
\(b\), extends \(p\), and satisfies \(t\res a\le q\).
\end{lem}
\begin{proof}
Induct on \(b\). Equality is immediate, and at a successor apply the
induction hypothesis to the restriction to the predecessor and use
Lemma~\ref{successor}. Suppose \(b\) is a limit and \(a<b\).
Take \(a=a_0<a_1<\cdots\) in \(M\cap b\) cofinal in \(M\cap b\).
This only requires cofinality in the countable trace on \(M\).

Enumerate the relations as before. Start with \(p_0=p,\ q_0=q\).
Maintain decreasing \(p_n\in M\cap\PP_b\), good \(q_n\) at \(a_n\)
and \(q_n\le p_n\res a_n\). For \(A_n\) use the relation in \(M\)
\[
 R_n(r,v)\iff r\in\PP_{a_n}\ \land\
  \exists s\in\PP_b\ (s\le p_n,\ r\le s\res a_n,\ A_n(s,v)).
\]
If some \(r\le q_n\) satisfies \(R_n(r,d)\), use goodness of \(q_n\)
to find \(u\in L^{q_n}_d\) and \(w\in M\cap\PP_{a_n}\) with \(q_n\le w\)
and \(R_n(w,u)\). Take a witness \(s\) in \(M\), and put \(p_{n+1}=s\).
Otherwise take \(p_{n+1}=p_n\). In either case
\(q_n\le p_{n+1}\res a_n\).
Apply induction up to \(a_{n+1}\) to \(p_{n+1}\res a_{n+1}\) and \(q_n\).
Strengthen the resulting good \(q_{n+1}\) to increase the height.

Fuse the \(q_n\) to \(q_*\in\PP_b\). It extends all \(p_n\), since each
coordinate of \(S_{p_n}\) belongs to \(M\cap b\) and is eventually
below \(a_j\), and the height and ladder requirements also persist.
If some \(s\le q_*\) satisfies \(A_n(s,d)\), then \(s\res a_n\)
witnessed the positive alternative for \(R_n\). Its chosen \(p_{n+1}\)
and \(u\) witness goodness at \(b\), since the ladder at \(d\) is fixed.
\end{proof}

Define the generic graph \(G\) on \(W\) by putting in an edge \(\{u,v\}\)
for \(u<v\) exactly when \(u\) is on the generic ladder \(L_v\), the
unique ladder fixed by any generic condition reaching height \(v\).

\begin{prop}\label{chromatic}
For every choice of the predicates the forcing \(\PP\) preserves
\(\omega_1\) and forces \(\chi(G)=\aleph_1\).
\end{prop}
\begin{proof}
Countable closure preserves \(\omega_1\) by deciding an alleged countable
enumeration one term at a time and taking a lower bound. The graph has
at most \(\aleph_1\) vertices. Suppose \(p\) forces that \(\dot f:W\to\omega\)
is proper. Take \(M\) containing \(p\) and the relations
\(A_n(r,v)\) saying that \(r\in\PP\), \(r\le p\) and
\(r\force\dot f(v)=n\). Lemmas~\ref{zero} and \ref{extend} give a good
\(q\le p\) at \(K\). Some \(r\le q\) decides \(\dot f(d)=n\).
By \eqref{good} there are \(u\in L^q_d\) and \(s\ge q\) satisfying
\(A_n(s,u)\). Now \(r\) forces equal values on the edge \(\{u,d\}\),
a contradiction.
\end{proof}

\section{A set of stages suffices}\label{book}
The apparent circularity is that the tests \(N_a\) should take care of
all colourings in the final model, while the tests are needed to define
the forcing itself. We schedule tables of \emph{preconditions}. A uniform
compatibility estimate allows us to select a suitable table after the
forcing has been defined.
An alternative that uses a chain condition instead of this estimate
is given in Appendix~\ref{antichains}.

\begin{lem}\label{link}
There is a map \(k:\mathrm{Pre}\to I\), \(\abs I\le\lambda\),
independent of the predicates \(N_a\), such that any two conditions in
\(\PP\) with the same image have a common extension. Moreover \(k(p)\)
and \(S_p\) determine \(p\).
\end{lem}
\begin{proof}
Fix \(T=\mathcal P(\mathcal P(W))\), of size \(\lambda\), and an injection
\(j:K\to\mathcal P(T)\). For each \(p\) choose a sequence \(t_p:\omega\to T\)
such that
\[
             m_p(a)=\{n:t_p(n)\in j(a)\}
\]
is injective on \(S_p\). One test in the symmetric difference suffices
for each pair of distinct elements of this countable support. Pad with
an arbitrary test if necessary. Take
\[
 k(p)=\bigl(h_p,L^p,t_p,\{(m_p(a),f^p_a):a\in S_p\}\bigr).
\]
Here columns and ladders are extended by defaults as described above.
The number of possible ladder systems is at most \(2^{\aleph_1}\), the
number of test sequences is at most \(\lambda^{\aleph_0}=\lambda\),
and the last entry belongs to the power set of a set of size at most
\(2^{\aleph_1}\). Thus \(\abs I\le\lambda\). Knowing the support recovers
every column.

Equal keys give equal heights and ladders and agree on every common
column, since the masks distinguish the stages within either support.
Combine the columns on the union of the supports. At any coordinate
the tests come from one of the conditions, and the restriction of the
union extends its restriction. Induction on the coordinate proves
legality by persistence of both tests. This argument works for arbitrary
predicates.
\end{proof}

\begin{lem}\label{schedule}
There is a choice of predicates such that for every relation
\(Z(r,u,v)\) on preconditions and pairs, hereditary under strengthening
of \(r\), some \(a<K\) has the following property. For every
\(p\in\PP\) with \(a\in S_p\), if \(u\in L^p_v\) and
\(f^p_a(u)=f^p_a(v)=(i,m)\), then
\[
                p\force_{\PP}[Z(\,\cdot\,,u,v)=i].
\]
\end{lem}
\begin{proof}
By Lemma~\ref{link} the number of preconditions is at most
\(\lambda\cdot\abs K^{\aleph_0}=\abs K\).
A table is a partial map \(D:I\times W\times W\rightharpoonup\mathrm{Pre}\).
There are at most \((\abs K+1)^\lambda=\abs K\) tables.
Arrange that each occurs unboundedly often in a list
\((D_a)_{a<K}\), using a surjection from \(K\) onto the product of the
set of tables with \(K\). Each table occurs \(\abs K\) times, hence on
an unbounded set since \(K\) is initial. Define
\[
  N_a(r,u,v)\iff
       \exists k\in I\quad D_a(k,u,v)\text{ is defined and }r\le D_a(k,u,v).
\]
This completes the definition of \(\PP\). In particular the
list is not filtered for legality. At stage \(a\), even a cell
mentioning a later coordinate is harmless since no \(r\in\PP_a\)
can extend such a record.

Now take \(Z\). In each cell \((k,u,v)\) select one \(s\in\PP\)
with \(k(s)=k\) and \(Z(s,u,v)\) when such a condition exists. Leave
the other cells blank. The union of the supports of the selected
conditions has size at most \(\lambda\), whereas
\(\cof(K)>\lambda\) by K\"onig's theorem. Choose an occurrence \(a\)
of this table strictly above that union. Every selected \(s\) belongs
to \(\PP_a\).

Take an equal-column edge as in the lemma. If \(i=0\) and
\(r\le p\) satisfies \(Z(r,u,v)\), the table has a selected \(s\) at
\((k(r),u,v)\). By Lemma~\ref{link}, take a common extension \(t\)
of \(r,s\). Then \(t\res a\le p\res a\) and \(t\res a\le s\), violating
the zero test in \eqref{legal}. If \(i=1\), let \(r\le p\) be arbitrary.
By the one test take \(y\le r\res a\) in \(\PP_a\) extending a selected
\(s\) for the pair. Lemma~\ref{fill} gives \(t\le r\) with
\(t\res a=y\). Then \(t\le s\), so \(Z(t,u,v)\) holds. This proves
density and the lemma.
\end{proof}

\section{The negative model}\label{conclude}
\begin{proof}[Proof of Theorem~\ref{main}]
Use the predicates from Lemma~\ref{schedule}. The size, closure and
chromatic assertions were proved above. Given a name for a set of
edges, use the relation saying that the condition forces membership
of the given unordered pair in that name. Extend this relation to
preconditions by taking the downward closure of the positive
conditions. On legal conditions this agrees with the original relation.
An edge colouring defined only below a condition can be treated by
the same argument below that condition.

Take \(a\) from Lemma~\ref{schedule}. The generic union of column \(a\)
is a total function \(f_a:W\to 2\times\omega\), by density of reaching
any height and including \(a\). On a class \(f_a^{-1}(i,m)\), every
induced edge has membership bit \(i\). Indeed, a condition recording
that edge and both column values satisfies the corresponding test in
the full poset. For bit one, conditions forcing membership are dense
below it. For bit zero there is no extension forcing membership.
The forcing theorem gives the assertion in the extension.
\end{proof}

\begin{remark}[Sharpness of the palette]
The binary assertion implies the same conclusion for each finite palette
by taking the common refinement of finitely many countable partitions
encoding the bits of a colour. It cannot be extended to all countable
palettes for this graph. Colour an edge from \(u\) to \(v\), \(u<v\),
by the position of \(u\) in the increasing enumeration of \(L_v\),
starting at zero. This position is finite. Each colour gives at most
one smaller neighbour per vertex, hence a forest, since the largest
vertex of a cycle would have two smaller neighbours. A countable
partition into sets homogeneous for this colouring would make \(G\)
countably colourable by using a bipartition inside each class.
\end{remark}

\section{The positive direction and the formal checks}\label{positive}
For completeness, here is the \(\kappa=\aleph_0\) argument of Hajnal
and Komj\'ath \cite[Theorem 1]{HK} in the notation of this paper.
Force with finite sequences of natural numbers, ordered by extension,
and write \(g\) for the generic sequence. This is a presentation of
\(\operatorname{Add}(\omega,1)\). Coding each entry \(n\) by \(n\)
ones followed by a zero identifies this order with the dense subset
of finite binary strings consisting of the empty string and strings
ending in zero. Binary strings in turn are dense among finite partial
binary functions on \(\omega\). This countable forcing preserves \(\omega_1\). Fix ground-model maps \(e_\alpha:\omega\to\omega_1\)
whose ranges contain every \(\beta<\alpha\), for \(\alpha<\omega_1\).
For \(\beta<\alpha\) let \(j_\alpha(\beta)\) be the least index mapping
to \(\beta\).

Work below a condition specifying a graph of chromatic number
\(\aleph_1\), on an ordinal as vertex set after relabelling, and a
proper colouring with classes \(A_\alpha\), \(\alpha<\omega_1\).
For an edge \(\{x,y\}\) with \(x\in A_\beta,\ y\in A_\alpha,\ \beta<\alpha\),
let \(n\ge j_\alpha(\beta)\) be least such that \(g\res n\) extends
the starting condition and forces the edge and the two indicated
memberships. Colour the edge by \(e_\alpha(g(n))\). The definition
only needs the first \(n\) entries to determine \(n\), leaving the
next entry free.

Given a countable vertex colouring in the extension with classes
\(B_i\), choose for each vertex \(x\) a prefix \(p(x)\) of \(g\)
forcing \(x\in B_{i(x)}\) for a name of this colouring. Some fibre
\(L\) of \((p(x),i(x))\), say for \((p,i)\), has uncountable chromatic
number, since there are countably many fibres. If \(B_i\) misses colour
\(\xi\), take a prefix \(r\) forcing this omission. Some \(\alpha>\xi\)
has infinitely many distinct smaller \(\beta\) with an edge between
\(A_\beta\cap L\) and \(A_\alpha\cap L\). Otherwise colour the indices
up to \(\xi\) injectively in \(\omega\), then colour subsequent indices
in order avoiding only finitely many earlier neighbours. This would
countably colour \(L\).

Choose such a \(\beta\) with \(j_\alpha(\beta)\ge\max(\abs p,\abs r)\)
and a corresponding edge. Its defining prefix \(g\res n\) extends
both \(p\) and \(r\). Extend this prefix by one entry \(\tau\) with
\(e_\alpha(\tau)=\xi\). The shortest deciding prefix for that edge
is unchanged, as the earlier prefixes are the very same conditions.
The extension need not lie on the original generic branch. What
matters is that it extends both \(p\) and the condition \(r\) that forced
the omission.
Thus this extension forces an edge of colour \(\xi\) inside \(B_i\),
contradicting \(r\). This proves \(Q\) in the extension.

\paragraph{Scope of the Lean proof.}
The Lean 4.34.1 project proves the following metatheorems
for the negative direction. The public baseline is revision
\href{https://github.com/jrusakie/erdos-1176/tree/c2c87bbb45b11f3fe9b1222f989adfe6713e39c4}{\code{c2c87bb}}.
In the following list, names without a namespace are in
\code{Erdos1176.Main}.
\begin{description}[leftmargin=1em,style=nextline]
\item[\code{faithful}] In Lean's universe of sets, the first-order sentence
\(Q\) is equivalent to the proposition in Formal Conjectures \cite{FC}.
The equivalence is universe-polymorphic in the vertex type. The statement
and its chromatic cardinal are compared with the upstream sources.
\item[\code{small\_forcing}] There exists a partial order with top in
\code{Type 0} whose top forces each axiom of ZFC and \(\neg Q\).
The stages and the vertices are in the same universe.
\item[\code{exists\_model}] A nonempty countable structure satisfies all
ZFC axioms and falsifies \(Q\). No external transitivity or well-foundedness
is claimed for its membership relation.
\item[\code{not\_provable}] The first-order calculus does not derive \(Q\)
from ZFC. The formal consistency conclusion also appears as
\code{Erdos1176.Final.consistent\_not\_Q}.
\end{description}
The proof uses the syntax, model construction and forcing infrastructure
of \cite{OAI,OCA}. It builds a countable family closed under explicit
operations in place of the elementary substructure in the exposition.
The formal model existence and nonderivability theorems are in Lean's
metatheory. Corollary~\ref{ind} uses ordinary set forcing over ZFC and
the positive theorem of \cite{HK}.

\paragraph{Formal transfer.}
The separate library \code{Puente} proves the negative consistency
implication with GCH. Its stage order uses a Hartogs bound followed by
a well-order of the table codes, with a final level added. It need not
be the particular ordinal of Section~\ref{book}. The quantitative
statements about the latter order have separate certificates.
It gives explicit first-order formulas for the forcing relation and for
a constructible inner model, and hence a computable translation
\(\varphi\mapsto\varphi^*\) of sentences. The code uses
\(\psi=\mathsf{GCH}\land\neg Q\) as a single extra axiom.
The file \code{Interfaz.lean} proves the passage from two axioms to
their conjunction for every conclusion by natural deduction.
Theorem \code{derives\_translation} thus gives the following. If
\(\ZFC+\mathsf{GCH}+\neg Q\) derives \(\varphi\), then ZFC derives
\(\varphi^*\). Theorem \code{refutes\_translation} states that ZFC
derives the negation of \(\bot^*\). Theorem
\code{main\_relative\_consistency} is the resulting implication
\(\Con(\ZFC)\Rightarrow\Con(\ZFC+\mathsf{GCH}+\neg Q)\), with no further
hypothesis. The argument is carried out inside an arbitrary countable
model of ZFC, which need not be well-founded, and does not use the
existence of a model proved in \code{exists\_model}. Here
\(\mathsf{GCH}\) is stated with injections between sets.
Derivations are obtained from the completeness theorem in Lean's
metatheory. We do not claim a primitive recursive transformation of
derivations or a proof in a weak base theory. The library \code{Puente} was written by
Claude Opus 5.6 during a private audit and awaits human review.
In \code{Semantica.lean}, \code{Auditoria1176.gch\_exact} checks that
in Lean's universe of sets the GCH sentence says that
\(2^\kappa=\kappa^+\) for every infinite cardinal \(\kappa\).
The theorem \code{using\_closed\_proofs} states the negative
consistency implication using derivations of falsity with no free variables.
The supplementary file \code{Interna.lean} also verifies the successor
interpretation in any membership model of ZFC. Among internally coded
sets, the power set of an infinite set has the least cardinality
strictly above that of the set. This comparison uses internal
injections throughout. In the same file \code{via\_translation}
combines the two separate assumptions GCH and \(\neg Q\) by natural
deduction, then uses the translation and refutation theorems above.
The result \code{with\_GCH} rules out a derivation of \(Q\) in
\(\ZFC+\mathsf{GCH}\) assuming \(\Con(\ZFC)\).

The file \code{Testigo.lean} extracts a separate statement about the
graph used in the extension. Given the combinatorial core and a
generic filter over a countable model, \code{graph\_in\_extension}
checks, for the same vertex and edge names, that the vertices form
the internal \(\omega_1\), the edge relation is a graph, and it admits a
proper colouring by \(\omega_1\) but none by \(\omega\).

\paragraph{The Cohen proof in Lean.}
The six modules of \code{Positiva} formalize the specialization of
\cite[Theorem 1]{HK} above. Here are the differences worth checking.
The strings are finite \emph{in the ground model} \(M\).
Write \(W\) for the Hartogs well-order of its natural numbers.
An internal injection between copies of ground sets \(X,Y\) in
the extension yields an injection \(X\to Y\times P\) in \(M\).
Indeed, choose a condition below which no stronger condition witnesses
a collision in the name of the graph of the map. For each \(x\) there
is a condition below it witnessing a value at \(x\). Choose these
value--condition pairs in \(M\). This proves that \(W\) remains
uncountable. The internal \(\omega_1\) of the extension therefore
embeds into the copy of \(W\). A name for the vertex set likewise
supplies a ground set into whose copy the vertices inject. Vertices
outside the image are isolated. The edge relation and the proper
colouring can both be new.

In \code{Positiva.hk}, \(e_b\) covers the closed segment through \(b\),
and \(j_b(a)\) is any fixed position of \(a\le b\). Take a common
strengthening of the class and omission conditions on the branch,
of length \(m\). The extension argument above implies that for every
edge in the chosen fibre with labels \(a<b\) and \(b\ge\xi\),
we have \(j_b(a)<m\). In \(M\), greedily colour the graph on \(W\)
joining \(a<b\) when \(j_b(a)<m\). Each \(b\) has at most \(m\)
earlier neighbours. If \(k\) is the resulting colouring, the pair
\[
              \bigl(k(a),j_\xi(a)\bigr)
\]
countably colours the fibre by its labels \(a\). The first coordinate
separates the endpoints when \(b\ge\xi\), the second when \(b<\xi\).
Use a default value of \(j_\xi\) beyond \(\xi\).
This contradiction uses only internal recursion.
The map back to the required palette is a surjection, and orienting
each unordered edge by its distinct labels gives a unique colour.

In \code{Positiva.Conserva} the evaluation of ground subsets of
\(\Delta\times P\) covers the new subsets of the copy of \(\Delta\).
For infinite ground \(\Delta\), countability of \(P\) and ground GCH
bound this family by the ground Hartogs number of \(\Delta\).
Comparison with that well-order gives the GCH dichotomy in the
extension. Every infinite set there is internally equinumerous
with a copy of an infinite ground set, so this covers new sets as well.
The proof of \(Q\) itself does not require GCH.

\paragraph{The common statement.}
In \code{Positiva.Final}, \code{forced\_Q} uses a single order
for \(\mathsf{GCH}\land Q\) over a model of \(\ZFC+\mathsf{GCH}\).
The same constructible interpretation removes GCH from the hypothesis.
With \(T=\ZFC+\mathsf{GCH}\), \code{both\_relative\_consistencies}
and \code{independence} give, assuming only \(\Con(\ZFC)\),
\[
 \Con(T+Q)\ \land\ \Con(T+\neg Q),\qquad
 T\nvdash Q\ \land\ T\nvdash\neg Q .
\]
These are two theories. In \code{Conjunta.lean}, \code{same\_sentences}
checks the shared definitions with ZFC expanded as ZF plus Choice.
The theorem \code{by\_translations} derives the two consistency
implications for closed proofs directly from the translations and
refutations of translated falsity. Weakening also gives
nonderivability of either sign in ZFC under the same hypothesis.

\paragraph{Other checks.}
The supplement \code{Palette.lean} checks the two combinatorial
implications of Remark~12 for an oriented edge predicate.
Applying them inside the extension is a paper corollary.

In the separate audit supplement, \code{Audit.lean} proves closure
and the displayed original size bound for the same witness, and
gives a coordinate deciding membership in any named set on every
recorded edge with equal entries. This is a forcing-level lemma.
In the smaller variant of Appendix~\ref{smaller},
\code{Second1176.joint} in \code{NamedEdges.lean} combines the order
bounds with the graph and chromatic assertions. For any name for a set
of edges it supplies one total column. For a named class a bit is decided
densely before the edge and its endpoints are chosen. It then determines
membership for every such edge at all stronger conditions. This last
clause is stated using the forcing relation directly.

\paragraph{Provenance.}
This research draft was prepared with extensive AI assistance.
Claude Opus 5.6 produced the initial forcing proof and formal development.
OpenAI Codex (GPT-6) checked and revised that development, supplied the
bounded set of stages and compatibility argument, and prepared this
exposition. For this revision OpenAI Codex (GPT-6.3-Astra)
audited the argument, developed the smaller order, added Appendices A and B and the supplementary
Lean files, and checked the cited statements and the pinned build.
A further Claude Opus 5.6 review of a mathematical extract prompted
clarifications in Lemma~5 and Appendix~\ref{smaller}. GPT-6.3-Astra
evaluated the review, wrote the additional named-edge check and
prepared the second revision.
The bookkeeping of Appendix~\ref{antichains} was developed by GPT-6.3-Astra
from a suggestion of Claude Opus 5.6 restricted to GCH. Claude Opus 5.6
checked the version without GCH, added Remark~\ref{ccnotlinked} and wrote
the text of that appendix.
GPT-6.3-Astra integrated these changes and wrote the additional
semantic and proof-calculus checks in \code{Semantica.lean},
\code{Interna.lean} and \code{Esquemas.lean}, the last-row example and
its combinatorial check in \code{Obstruccion.lean}, and the
interface tests in \code{Interfaz.lean}. It extracted \code{Testigo.lean}
from the proof in \code{Puente}. Claude Opus 5.6 wrote the six modules of
\code{Positiva} and supplied further AI-assisted checks of that proof.
GPT-6.3-Astra reviewed the positive construction, wrote
\code{Conjunta.lean}, prepared the account of the formal argument
and developed the joint verification scripts.
The technical
supplement records the software versions and the scope of the kernel
checks.
The appendices and revisions still await the author's review.
Prior results, adapted software and their licences are
identified here and in the project notices. No external verification
or priority ruling is implied.

\appendix
\section{From the construction to relative consistency}\label{transfer}

The background result here is the ordinary set forcing theorem, including
preservation of each ZFC axiom instance and the finite-fragment form of
the generic model theorem \cite[Chapter VII, Sections 1--4 and 9]{Kunen}.
The sentence \(Q\) uses unordered pairs of distinct vertices and set
graphs on arbitrary sets. We detail how to use this background without
postulating a transitive model of ZFC.

\paragraph{The ground-theory assertion.}
ZFC proves that a nonempty set order with top forces \(\neg Q\).
For this fixed sentence the assertion is first order. Its proof has
the following dependencies.
\begin{enumerate}
\item Choose \(W,\lambda,K\). Form the set of raw records, fix separating
sequences by choice, and list the partial tables. A table entry need
not be legal. Its comparison with a raw record uses only their entries.
Legality at a coordinate uses only the corresponding earlier partial
order. Thus the definition is set recursion of length \(K+1\).
\item Restriction and filling project the order onto every earlier
order. Fusion decides an entire proposed sequence of ordinals of
length \(\omega\) below a stronger condition. The old \(\omega_1\)
is still uncountable, and its members retain their old injections
into \(\omega\).
\item For each name for a proper countable colouring and condition
forcing this, form the sequence of decision relations using
definability of forcing. Take the countable elementary substructure
only now. It is an elementary substructure of a set structure in the
ground universe. Its trace and Sections~3--5 contradict the proposed
proper colouring. The identity colouring gives the upper bound.
\item Fix any condition \(p_0\) and name \(\dot X\) which \(p_0\)
forces to be a subset of the edges. On raw records put
\[
 Z(r,u,v)\ \longleftrightarrow\
 \exists s\in\PP\ \bigl(r\le s\le p_0\ \land\
 s\force\{\check u,\check v\}\in\dot X\bigr).
\]
On legal records below \(p_0\) this is exactly positive forcing.
It is a ground set by separation, even for a name for a new subset.
Its one-witness table already occurs in the list. We need no claim
that the name belongs to an earlier extension.
\item Conditions reaching any given \(v\) and containing the resulting
coordinate \(a\) are dense. A condition below \(p_0\) recording an
edge with equal entries forces membership when the bit is one, by
density, and forces nonmembership when the bit is zero, by negation.
Any alleged offending edge can first be decided as a pair of ground
ordinals and the condition then extended to record the column and
ladder. Old entries cannot change. Thus \(p_0\) forces that the fibres
of this single column work simultaneously. Apply this to the zero
fibre of any proposed edge colouring. Code \(2\times\omega\) in
\(\omega\). Every fibre misses a colour, including the empty ones.
\end{enumerate}

\paragraph{Translation of a contradiction.}
Given a derivation of absurdity from \(\ZFC+\neg Q\), use an order
satisfying the preceding assertion as a parameter. Translate the
formulas of this particular finite proof by forcing, with free
variables ranging over names. For each ZFC axiom actually used the
forcing theorem supplies a ZFC proof of its translation. For the
extra axiom use the construction. Soundness of the forcing
interpretation for first-order logic yields that the top forces
absurdity. Equivalently, in the regular open completion, consequences
of the given axioms have Boolean value one, whereas absurdity has
value zero. The order is nonempty, so the completion is nontrivial.
Discharge the parameter by existence. This converts the given
contradiction into a ZFC contradiction. We never need a truth
predicate for the universe. Hence
\[
  \Con(\ZFC)\ \Longrightarrow\ \Con(\ZFC+\neg Q).
\]

\paragraph{Alternative check by finite fragments.}
For each fixed finite list \(F\) from \(\ZFC+\neg Q\), ZFC proves
that some nonempty set \(A\), with inherited membership, satisfies
the conjunction of the formulas of \(F\) relativized to \(A\).
Indeed take a finite ground fragment sufficient for the construction
and the generic model theorem for this list. Include the auxiliary
requirements for names, valuation, the truth lemma and the proofs of
the listed axiom instances. Such a fragment suffices by the
finite-proof form of that theorem \cite[Chapter VII]{Kunen}.
In ZFC, reflection into a rank segment, downward L\"owenheim--Skolem
and transitive collapse give a countable transitive model \(M_0\)
of this \emph{fragment}. Inside \(M_0\) use its own cardinals,
sequences and tables. Outside \(M_0\) enumerate its dense sets and
take a generic filter. The set \(A=M_0[G]\) works. External closure
of the order computed in \(M_0\) is unnecessary. The fragment may
depend on \(F\).

If \(B\) is consistent and proves each such existence sentence for
finite lists from \(T\), take a model \((D,R)\) of \(B\) by completeness.
For its witness \(a\in D\) use the domain \(\{x\in D:x\,R\,a\}\)
with the restricted relation. Induction on each actual formula
identifies relativized satisfaction with satisfaction in this domain,
even for externally ill-founded \(R\). Each finite fragment of \(T\)
is consistent, hence so is \(T\) by finite support of derivations.
The supplement \code{Transfer.lean} checks this last general argument,
including relativization. Its hypothesis is precisely the family of
base-theory proofs above. Constructing those proofs in the object
calculus remains outside that particular check. The separate
translation in Section~\ref{positive} bypasses this family of proofs.

\section{Smaller bookkeeping and cardinal arithmetic}\label{smaller}
This refinement uses the ranges of the data in Section~6.
Theorem~\ref{main} retains the original bound to match the Lean
construction. A separate Lean variant verifies the smaller size and linked cover
for the continuum parameter, together with closure and the forcing
conclusion. The exact cardinal arithmetic for this particular order
and the assertion about the same graph after adding a Cohen real
are proved on paper. The separate formal consistency theorem with
GCH in Section~\ref{positive} does not identify the two forcing orders.

\begin{prop}
Write \(\rho=2^{\aleph_0}\) in the ground universe.
For any \(\mu\ge\rho\) with \(\mu^{\aleph_0}=\mu\), one may
use \(K\) of cardinality \(2^\mu\) and a cover by \(\mu\) linked
sets. In particular an order of size at most \(2^{\rho}\)
suffices in ZFC. With \(\mu=\rho\) it forces CH and
\(2^{\aleph_1}=(2^{\rho})^V\), where the right side is a
preserved ground cardinal.
\end{prop}
\begin{proof}
Replace \(T\) by any set of size \(\mu\). For each fixed countable
height the ladders are coded by a subset of a countable square,
and a column by a countable sequence in a countable alphabet.
There are at most \(\rho\) choices for each. Across all heights
this remains true since \(\aleph_1\le\rho\).
A mask is a real. The last component of the key is a \emph{countable}
set of mask--column pairs, so has at most
\(\rho^{\aleph_0}=\rho\) possibilities, including the
empty set. The test sequence has at most \(\mu\) possibilities.
Use the range of the key function as \(I\).
Compatibility still follows from agreement on common columns.
Sections~3--5 work for any ordinal of stages and arbitrary predicates.
The cardinal estimates enter in counting preconditions, counting tables
and bounding the union of the selected supports. With \(\kappa=2^\mu\),
\(\kappa^{\aleph_0}=\kappa^\mu=\kappa\) and
\(\operatorname{cf}(\kappa)>\mu\). These are precisely the estimates
needed for the supports, tables and choice of a late occurrence.

Take \(\mu=\rho\). Antichains have size at most \(\rho\),
so \(\kappa\) is preserved. For each ground real \(r\subseteq\omega\)
it is dense to code \(r\) on a fresh ladder. Given \(p\), set
\(\alpha=h_p+1\) and \(v=\alpha+\omega\). Extend the ladder part
to \(v\) with \(L_v=\{\alpha+n:n\in r\}\) and all intervening
ladders empty. The bounded initial segments of \(L_v\) are finite.
Lift from level zero by Lemma~\ref{fill}. Reading the codes at
\(\alpha+\omega\) for all \(\alpha<\omega_1\) covers all old reals.
Closure adds no reals, and \(\omega_1\) is preserved. This proves CH.
In particular the forcing can collapse the old continuum.

For any two distinct stages first include both in the support,
then add a new top with empty ladder and give the two columns distinct
values there. Legality follows by persistence, so the generic columns
are pairwise distinct. They give \(\kappa\) subsets of \(\omega_1\)
by coding their graphs. Conversely each subset name is equivalent
to one described by an antichain of positive decisions for each
ordinal below \(\omega_1\), maximal among positive decisions. Indeed
any positive decision is compatible with a selected one, so the
selected cones are dense below it. There are at most
\((\kappa^{\rho})^{\aleph_1}=\kappa\) such codes in the ground
universe. This gives the other inequality.
\end{proof}

\paragraph{Code for the smaller order.}
In the separate variant, \code{Stage.lean} stores the ladder relation
as a countable set of pairs and each column as its countable graph
through the height. The last field is a countable set of masks paired
with these graphs. The height recovers the default values outside
the domain. The proof of \code{key\_spec} decodes exactly the
agreement needed by the original compatibility proof.
\code{Capacity.lean} bounds countable subsets by an optional sequence,
using the empty option for the empty set. All later arguments are
unchanged. The theorem \code{Reduced1176.certificate} in
\code{AuditSharp.lean} combines the conclusions for one order.
\begin{cor}
If ZFC is consistent, so are \(\ZFC+\mathsf{GCH}+\neg Q\)
and \(\ZFC+\mathsf{GCH}+Q\).
More precisely, \(\ZFC+\mathsf{GCH}\) proves the existence of
a forcing \(\PP\) and a graph name \(\dot G\) such that \(\PP\)
forces GCH and that \(\dot G\) is a graph on \(\omega_1\)
of chromatic number \(\aleph_1\) with the binary partition property
of Theorem~\ref{main}.
The two-step forcing \(\PP*\operatorname{Add}(\omega,1)\) forces GCH,
\(Q\) and \(\chi(\dot G)=\aleph_1\), with the first-stage name
lifted to the iteration.
\end{cor}
\begin{proof}
Work first in \(\ZFC+\mathsf{GCH}\).
The smaller order has size at most \(\aleph_2\), is countably closed
and has the \(\aleph_2\)-chain condition. Thus it preserves cardinals
and cofinalities. CH was proved above. For each infinite
\(\nu\ge\aleph_1\) there are at most
\((\aleph_2^{\aleph_1})^\nu=2^\nu\) ground codes for subsets of
\(\nu\), by the same antichain argument. Old subsets remain
distinct, so GCH persists. The countable Cohen forcing also preserves
GCH and forces \(Q\) by Section~\ref{positive}. Indeed, in the intermediate
model, the Cohen order \(C\) is countable and ccc. A name for a subset of
any infinite cardinal \(\nu\) can be coded by a subset of \(\nu\times C\)
using antichains of positive decisions. Thus there are at most
\(2^\nu\) codes. Cardinals and the distinction between old subsets
are preserved. This estimate includes \(\nu=\aleph_0\) even though
Cohen forcing adds a real.
If a condition in that countable order forced a proper colouring of
the old graph by natural numbers, choose in the ground model, for
each vertex, a stronger condition deciding its colour. The pair
consisting of this condition and the decided integer is a proper
countable ground colouring, a contradiction. In particular, the zero fibre of any witness for this graph
after Cohen forcing must be new. An old zero fibre would retain its
old homogeneous partition, contradicting the witness property.
In fact the preservation argument works for any countable union
of linked sets of conditions. Replace the deciding condition by
its linked-set index in the ground colouring. Two adjacent vertices
with equal codes would have compatible conditions deciding the same
integer, which is impossible. The combinatorial step is checked in
\code{Palette.lean} as \code{linked\_obstruction}.

For each sign, apply the proof translation in Appendix~\ref{transfer}
with base theory \(\ZFC+\mathsf{GCH}\). The additional ground axiom
is available when proving that the relevant order preserves GCH.
The constructible universe theorem gives
\(\Con(\ZFC)\Rightarrow\Con(\ZFC+\mathsf{GCH})\).
Composing the implications proves the two consistency claims.
This use of \(L\) puts no constructibility requirement on the final model.
\end{proof}

\section{Bookkeeping by small antichains}\label{antichains}
This appendix is an alternative to Section~\ref{book}. It replaces the keys
of Lemma~\ref{link} and the tables of Lemma~\ref{schedule} by maximal
antichains. The definition of the orders, Lemmas~\ref{fill}, \ref{fusion},
\ref{successor} and~\ref{extend}, and Proposition~\ref{chromatic} are used
unchanged. It is therefore a second proof of the bookkeeping only, and gives
no separate confirmation of the successor step.

Put \(\rho=2^{\aleph_0}\), \(\kappa=2^\rho\), and write \([W]^2\) for the set
of unordered pairs from \(W\). Then \(\abs{[W]^2}=\aleph_1\le\rho\).

\begin{lem}[Chain condition]\label{cc}
Let \(K\) be any ordinal and let the predicates be arbitrary. Every antichain
of \(\PP_K\) has size at most \(\rho\).
\end{lem}
\begin{proof}
Two conditions with the same height, the same ladders and the same columns at
their common coordinates have a common extension. Keep the height and the
ladders and take the union of the columns. By induction on the coordinate
\(a\) the restriction of the union to \(a\) belongs to \(\PP_a\) and extends
the restriction to \(a\) of whichever condition has \(a\) in its support, so
the tests of that condition persist.

Suppose that \(A\) is an antichain with \(\abs A>\rho\). Take a large regular
\(\theta\) and an elementary substructure \(U\) of \(H_\theta\) with
\(\abs U=\rho\), \(W\subseteq U\), \(A\) and the parameters in \(U\), and every
countable subset of \(U\) an element of \(U\). It is the union of a continuous
elementary chain of length \(\omega_1\) of structures of size \(\rho\), each
containing the countable subsets of the previous ones. This uses
\(\rho^{\aleph_0}=\rho\). Unlike the structures of Section~\ref{reflect}, \(U\)
is uncountable.

Choose \(p\in A\setminus U\) and put \(R=S_p\cap U\). The height of \(p\), its
ladders, \(R\) and the columns of \(p\) indexed by \(R\) are given by countable
sets of finite tuples from \(U\), so they belong to \(U\). By elementarity some
\(q\in A\cap U\) has the same height and ladders, support containing \(R\) and
the same columns at \(R\). Its support is a countable element of \(U\), hence a
subset of \(U\). Consequently \(S_p\cap S_q=R\). By the first paragraph \(p\)
and \(q\) are compatible. They are distinct, since \(q\in U\) and
\(p\notin U\). This contradicts the choice of \(A\).
\end{proof}

From now on \(K\) is the initial ordinal of size \(\kappa\).

\begin{lem}[Assignment of stages]\label{assign}
Let \(\mathcal D\) be the family of all subsets of \(\mathrm{Pre}\times[W]^2\)
of size at most \(\rho\). There is an injection \(D\mapsto a(D)\) from
\(\mathcal D\) to \(K\) such that \(S_s\subseteq a(D)\) whenever \((s,e)\in D\).
\end{lem}
\begin{proof}
There are at most \(\rho\) choices for the height and the ladders of a
precondition and at most \(\rho\) for a column of given height. Hence
\(\abs{\mathrm{Pre}}\le\kappa^{\aleph_0}=\kappa\) and
\(\abs{\mathcal D}\le\kappa^\rho=\kappa\). For \(D\in\mathcal D\) the union of
the supports \(S_s\), \((s,e)\in D\), has size at most \(\rho\), and
\(\cof(\kappa)>\rho\) by K\"onig's theorem, so it is bounded in \(K\). Well-order
\(\mathcal D\) in type at most \(\kappa\) and choose the values recursively. At
each step fewer than \(\kappa\) values have been used, while every final segment
of the initial ordinal \(K\) has size \(\kappa\). Regularity of \(\kappa\) is
not needed.
\end{proof}

Preconditions, \(\mathcal D\) and the assignment do not mention legality. Define
\[
 N_{a(D)}(y,u,v)\iff\exists s\ \bigl((s,\{u,v\})\in D\ \land\ y\le s\bigr),
\]
let \(N_a\) be the empty relation at the remaining stages, and form the orders
\(\PP_b\), \(b\le K\), of Section~\ref{cond} for these predicates. Put
\(\PP=\PP_K\).

\begin{prop}\label{onecolumn}
Let \(p_0\in\PP\) force that \(\dot X\) is a set of edges of \(G\). There is
\(a<K\) such that \(p_0\) forces the following for all \((i,m)\in\col\). If
\(i=1\), every edge of \(G\) inside the class \(f_a^{-1}(i,m)\) belongs to
\(\dot X\). If \(i=0\), none does.
\end{prop}
\begin{proof}
For \(e\in[W]^2\) put
\(Z_e=\{r\in\PP:r\le p_0,\ r\force\check e\in\dot X\}\). This set is closed
under strengthening. Let \(A_e\) be an antichain of \(\PP\), possibly empty,
that is maximal among those contained in \(Z_e\). Every element of \(Z_e\) is
compatible with an element of \(A_e\). By Lemma~\ref{cc} the set
\(D=\{(s,e):e\in[W]^2,\ s\in A_e\}\) belongs to \(\mathcal D\). Let \(a=a(D)\).
This single stage serves all pairs \(e\). Each \(s\in A_e\) is legal and has
support below \(a\), so \(s\in\PP_a\). Put
\(C_e=\{y\in\PP_a:y\le s\text{ for some }s\in A_e\}\).

We claim that for every \(p\in\PP\)
\begin{equation}\label{transfer-hit}
 (\exists r\in\PP)\ (r\le p\ \land\ r\in Z_e)\iff
 (\exists y\in\PP_a)\ (y\le p\res a\ \land\ y\in C_e).
\end{equation}
From left to right, take \(s\in A_e\) and a common extension \(t\) of \(r\) and
\(s\). Then \(t\res a\le p\res a\) and \(t\res a\le s\res a=s\). From right to
left, let \(y\le s\in A_e\). Lemma~\ref{fill} gives \(t\le p\) in \(\PP\) with
\(t\res a=y\). Then \(t\le y\le s\), hence \(t\in Z_e\).

Now let \(p\in\PP\), \(a\in S_p\), \(u\in L^p_v\) and
\(f^p_a(u)=f^p_a(v)=(i,m)\), and put \(e=\{u,v\}\). By \eqref{legal},
\(p\res a\) passes the test \([C_e=i]\) in \(\PP_a\). If \(i=0\), then
\eqref{transfer-hit} shows that no extension of \(p\) is in \(Z_e\). If \(i=1\)
and \(r\le p\), then \(r\res a\le p\res a\), so some \(y\le r\res a\) is in
\(C_e\), and \eqref{transfer-hit} for \(r\) gives an extension of \(r\) in
\(Z_e\). Thus \(Z_e\) is dense below \(p\).

Let \(H\) be a generic filter containing \(p_0\), and let \(e=\{u,v\}\) be an
edge with both ends in the class of \((i,m)\). By density some \(p\in H\) has
\(a\in S_p\) and height at least \(\max(u,v)\), and it records the edge and the
two values. We may take \(p\le p_0\). If \(i=1\), then \(H\) meets \(Z_e\). If
\(i=0\), no extension of \(p\) forces \(\check e\in\dot X\), since any such
extension would be in \(Z_e\). Hence \(p\force\check e\notin\dot X\).
\end{proof}

With Proposition~\ref{chromatic} this gives the conclusion of
Theorem~\ref{main} for an order of size at most \(2^{2^{\aleph_0}}\) all of
whose antichains have size at most \(2^{\aleph_0}\). Names for sets of edges
defined only below a condition \(p_0\) are covered by the statement. In the
estimates of Appendix~\ref{smaller} for subsets of \(\omega_1\) and of larger
cardinals only the size and this chain condition are used.

\paragraph{Under GCH.} One may take \(K=\omega_2\). For each \(\beta<\omega_2\)
there are at most \(\aleph_1\) preconditions with support in \(\beta\), since
\(\aleph_1^{\aleph_0}=\aleph_1\), and at most \(\aleph_2\) subsets of the product
of this set with \([W]^2\). List all pairs of a \(\beta\) and such a subset in
type \(\omega_2\), assigning to each a stage not below its \(\beta\). A set of
\(\aleph_1\) records has bounded support by regularity of \(\omega_2\). The rest
of the proof is the same.

\begin{remark}[Chain condition and linked covers]\label{ccnotlinked}
A cover by \(\rho\) linked sets implies that antichains have size at most
\(\rho\). The converse fails for these orders. Lemma~\ref{cc} holds for every
ordinal \(K\), whereas \(\PP_K\) is not a union of \(\rho\) linked sets when
\(\abs K>2^\rho\), for any choice of the predicates. Suppose that
\(\PP_K=\bigcup_{\xi<\rho}P_\xi\) with every \(P_\xi\) linked. For \(a<K\) let
\(g(a)\) be the set of pairs \((\xi,j)\in\rho\times2\) such that some
\(p\in P_\xi\) has \(a\in S_p\) and \(f^p_a(0)=(0,j)\). Given \(a\ne b\),
consider the condition of height \(0\) with support \(\{a,b\}\) and values
\((0,0)\) and \((0,1)\) at the vertex \(0\). It is legal because it records no
edge. It belongs to some \(P_\xi\), so \((\xi,0)\in g(a)\). It is incompatible
with every condition that has value \((0,0)\) in column \(b\) at \(0\), so
\((\xi,0)\notin g(b)\). Thus \(g\) is an injection of \(K\) into the power set of
\(\rho\times2\). For \(\abs K\le2^\rho\) a cover does exist by the keys of
Lemma~\ref{link} in the form of Appendix~\ref{smaller}. The argument of this
appendix does not produce it, and it does not need it.
\end{remark}

\paragraph{Status.} The file \code{PrefixTests.lean} verifies \eqref{transfer-hit}
and the resulting equivalence for each test. It treats abstract orders
with a projection and a predense set of witnesses. The chain condition, the assignment
of stages and Remark~\ref{ccnotlinked} are paper proofs.

\end{document}